\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{xcolor,lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={Hidden-bits statistical zero knowledge with few opening rules},pdfauthor={Saman Farhat}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\U}{\mathsf U}\newcommand{\NI}{\mathsf{NISZK}}
\newcommand{\E}{\mathbb E}
\newcommand{\MI}{\mathrm I}\newcommand{\KL}{\mathrm D}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Hidden-bits statistical zero knowledge with few opening rules}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Hidden-bits statistical zero knowledge with few opening rules},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Hidden-bits statistical zero knowledge with few opening rules}{Saman Farhat}

\begin{abstract}
In a hidden-bits proof, the prover alone sees a uniform random string. An opening rule selects positions one at a time and reveals every bit it reads. Each choice may depend on earlier answers. We consider one-message proofs with statistical zero knowledge, meaning that on true inputs the verifier's view can be simulated efficiently from the input alone with negligible statistical error. With at most four rules for the honest prover, we obtain exactly the same class of promise problems as when the entire string is public. The prover may inspect the whole string to choose a rule, and the rules may overlap arbitrarily. Verification is deterministic. On true inputs the honest prover succeeds with probability at least \(2/3\), and on false inputs every prover succeeds with probability at most \(1/3\). The equivalence extends to polynomially many rules if all open a common block, may query one further shared bit and otherwise use disjoint positions. We bound the loss of Shannon entropy when independent fair bits replace the unopened bits of an accepted proof. With 64 rules, completing accepted simulated proofs this way can yield higher entropy on false inputs than on true ones.
\end{abstract}
\section{What an opening tells the verifier}

Two provers each see two independent fair bits and reveal one of them, together with its position. The first prover tosses an independent fair coin to choose the position. The second reveals position 1 if the first bit is zero and position 2 if the first bit is one. Both reveal each position half the time. Yet when the second prover reveals position 2, the verifier knows the first bit as well.

Keep the revealed bit and toss a fresh fair coin for the other. With the first prover we recover the uniform distribution on pairs. With the second, half the time we keep a zero in position 1 and half the time we put a fair bit there. The reconstructed first bit is therefore zero three times out of four.

In a \emph{hidden-bits proof}, the prover alone sees a tape of independent fair bits. It can \emph{open} a position by showing the verifier its authentic value. One message gives the opened positions, their values and a certificate. Does the freedom to choose the positions let the prover establish more than it could if the tape were public?

We ask this question for proofs with \emph{statistical zero knowledge}. On a true statement, an efficient algorithm given the statement alone must be able to simulate the verifier's view. The error in the probability of any event must be negligible, that is, eventually smaller than every inverse polynomial in the input length. Exact agreement of the two distributions gives \emph{perfect} zero knowledge. Even then, the verifier may learn something about a hidden bit. We can simulate our second prover exactly by drawing two new bits and following its instructions.

With unrestricted openings, Feige, Lapidot and Shamir \cite{fls} obtained perfect zero knowledge in the hidden-bits model for \(\mathsf{NP}\), the languages with polynomially checkable witnesses (see also \cite[Theorem~1]{pass}). Pass and shelat identified the entire class for perfect zero knowledge in this model with \(\mathsf{AM}\), the class with Arthur--Merlin proofs in which the verifier sends public random coins and the prover replies \cite[Corollary~1]{pass}.

For comparison, suppose both parties see the random tape at the outset and the prover sends one message. The simulated view now includes the tape itself. The promise problems admitting such proofs with statistical zero knowledge form the class \(\NI\), short for \emph{noninteractive statistical zero knowledge} \cite{gsv}. In a promise problem we need only distinguish the designated true and false inputs.

\textbf{How much choice does one rule allow?}
An \emph{opening rule} reads the tape one bit at a time. Previous answers can determine where to read next and when to stop. The rule must open every position it reads. Thus one rule can give many different openings, but it cannot implement the second prover's choice above. Reading the first bit would commit it to revealing that bit. Two rules suffice if the prover can privately inspect the tape to choose between them. One always opens position 1 and the other always opens position 2.

We allow this private choice among rules fixed by the input, a witness when applicable and coins independent of the tape. The prover may use the entire tape again to write the certificate. Only the honest prover is restricted. A dishonest prover can try any authentic opening.

Theorem~\ref{th:four} gives exactly public-string \(\NI\) for up to four rules with arbitrary overlap. We assume a deterministic verifier. On true inputs the honest prover must succeed at least two thirds of the time. On false inputs no prover may succeed more than one third of the time. A single rule can open the entire tape, so the difficulty lies in turning a hidden-bits proof into a public-string proof.

\textbf{How much randomness must we recover?}
We can afford the kind of bias we saw in the two-bit example. Given an accepted simulated message, keep the opened bits and toss fresh fair coins for the rest. Call this \emph{fair completion}. On a false input every resulting tape admits an accepting proof. At most a third of the tapes can do so, since an unbounded prover could find a proof on each of them. For a tape of length \(m\), this bounds the uncertainty of the completion, measured by Shannon entropy, by \(m-\log_2 3\) bits.

For four rules we show that the entropy on true inputs exceeds this bound by a fixed amount. Fair completion spreads the accepted mass at each opening evenly over the tapes consistent with it. Several rules can send mass to the same tapes. Bounding this concentration suffices for three rules. For four we also bound how often the honest prover succeeds on tapes that receive little mass after completion. The entropy characterization of \(\NI\) due to Goldreich, Sahai and Vadhan \cite{gsv} then gives a public-string proof.

With 64 rules, six independent biases like the one in our example can reverse the entropy comparison (Proposition~\ref{prop:reverse}). This leaves the class question open. For larger families we can sometimes use the pattern of overlap. Fix the bits that every rule must open. If the remaining groups of positions are disjoint except for one optional shared bit, fair completion works for polynomially many rules (Theorem~\ref{th:shared}).

Another possibility is to recover the information conveyed by the choice itself. If a public algorithm can reproduce the distribution of the chosen positions on each tape, we can resample the missing bits conditional on the opening. A polynomial bound on the mean number of trials suffices (Theorem~\ref{th:public}).

We also ask how much the advice and coins specifying a rule reduce our uncertainty about the tape. This reduction is their \emph{mutual information} with the tape. With negligible probability of accepting a false input, a logarithmic information bound gives exactly \(\NI\) (Theorem~\ref{th:advice}). Section~\ref{sec:cycles} gives a concrete cost. In a proof that a directed graph has a cycle visiting each vertex once, the setup sometimes hides such a cycle. If the graph itself is a single cycle, the prover must then leave precisely the hidden edges unopened. For the repeated verifier studied there, success probability at least \(2/3\) on this graph costs \(\Theta(v\log v)\) bits of mutual information as the number \(v\) of vertices grows through powers of two.

\section{Opening rules and the entropy test}\label{sec:test}

A \emph{promise problem} specifies two disjoint sets of inputs, YES and NO. We require the protocol to distinguish these sets and impose no condition on inputs outside them. Fix an input \(x\) of length \(n\). The prover receives a \emph{hidden tape} \(R\) of \(m=m(x)\) independent fair bits. The protocol specifies \(m\), which is polynomially bounded and computable in polynomial time. Write \(\U_m\) for the uniform law on \(\{0,1\}^m\).

To \emph{open} \(J\subseteq\{1,\ldots,m\}\), the prover shows the verifier the positions in \(J\) and their authentic values \(R_J\), in increasing order of position. It also sends a string \(\pi\), the \emph{certificate}. The verifier sees the transcript \(T=(J,R_J,\pi)\). The transcript has polynomial length, and the verifier runs in polynomial time. We take the verifier to be deterministic except at the end of Section~\ref{sec:advice}.

An \emph{opening rule} is a binary decision tree. Each internal node queries a position and branches on its value. At a leaf the rule opens exactly the positions it queried. We may suppress repeated queries. The tapes leading to a leaf with opening \((J,b)\) form the set \(\{r:r_J=b\}\). Indeed, agreement on the queried bits forces agreement at every branch along the path. In particular, under the uniform tape law, the unqueried bits are independent and fair conditional on reaching the leaf.

Choosing the tree after seeing the tape can change this conditional law. Fix a YES input, the honest prover and, when applicable, a valid witness. A family of at most \(k\) trees, \(k\ge1\), may depend on these data and on random coins \(U\) independent of \(R\). Once we fix \(U\), the trees are fixed. The prover may inspect the whole tape and use further randomness to select one of them. The selected tree alone determines the opening. The prover may again use the whole tape and private randomness to write \(\pi\). Neither the verifier nor the simulator needs a description of the trees.

\emph{Completeness at least \(c_0\)} means that the honest prover succeeds with probability at least \(c_0\) on every YES input. \emph{Soundness at most \(s\)} means that every prover succeeds with probability at most \(s\) on every NO input. A dishonest prover has unlimited computation and may make any authentic opening, whether or not some tree in the family produces it.

We measure the \emph{total variation distance} between two laws by the largest absolute difference in the probabilities they assign to an event. An error is \emph{negligible} in \(n\) if it eventually falls below \(n^{-a}\) for every constant \(a>0\). For \emph{statistical zero knowledge} we require a single randomized algorithm, the simulator, that runs in strict polynomial time on \(x\) alone. On YES its output law must be within negligible total variation distance of the honest transcript law. The same simulator and error bound must work for every valid witness. There is no simulation guarantee on NO.

\subsection{A sampler for the hidden tape}

A transcript \((J,b,\pi)\) tells us which bits a compatible tape must contain. Its \emph{fair completion} keeps \(b\) on \(J\) and tosses an independent fair coin for each remaining position. We first describe the sampler we can construct from \(x\), then compare it on YES with the sampler we would have if we could run the honest prover.

Run the simulator independently up to \(n+1\) times. Discard malformed transcripts, including openings with repeated or out-of-range positions. Apply the verifier to the others and fairly complete the first one it accepts. If none is accepted, return \(0^m\). Denote the output by \(X_x\). The strict time bound lets us construct a circuit for this sampler in polynomial time. We take \(m\ge n\) throughout, padding the tape with unused independent bits if necessary.

On YES, let \(Y\) be the fair completion of an \emph{honest} transcript conditioned on acceptance. To compare \(X_x\) and \(Y\), couple each simulated trial with an honest one, that is, draw the two transcripts jointly so that they disagree with probability at most the simulation error \(\epsilon\). Such a coupling first matches the probability mass common to both laws. Use independent couplings across trials and the same completion coins on a match. Whenever the honest trials yield an acceptance, their first accepted transcript has the required conditional law. If they all fail, draw \(Y\) separately. The two outputs can differ only if some pair disagrees or all honest trials fail. Thus their variation distance is at most
\[
                    \eta=(n+1)\epsilon+(1-c_0)^{n+1}.
\]

We use Shannon entropy in bits, \(H(X)=-\sum_z\Pr[X=z]\log_2\Pr[X=z]\), with \(0\log_2 0=0\). Conditional entropy \(H(X\mid Z)\) averages the entropy of the conditional laws over \(Z\). The entropy of a bit that is one with probability \(t\) is
\[
                 h_2(t)=-t\log_2t-(1-t)\log_2(1-t),\qquad 0\le t\le1 .
\]
For \(\eta\le1/2\), the coupling gives
\[
                       |H(X_x)-H(Y)|\le h_2(\eta)+\eta m .
\]
Indeed, given either output, first record whether the two outputs differ. This flag costs at most \(h_2(\eta)\) bits on average. Only on a mismatch do we need up to \(m\) more bits to specify the other output. For constant \(c_0>0\) the entropy error is negligible.

On NO, let \(G_x\) consist of the tapes compatible with at least one accepting transcript. An unbounded prover can find such a transcript whenever one exists. Soundness therefore gives \(|G_x|\le s2^m\). Every completion of an accepted transcript belongs to \(G_x\), regardless of the simulator's behavior. Including the fallback \(0^m\), the sampler has at most \(s2^m+1\) possible outputs. Entropy is at most the logarithm of this count, so
\begin{equation}\label{eq:no}
                         H(X_x)\le m+\log_2(s+2^{-m}).
\end{equation}

On YES we need a lower bound. For the moment write \(g(r)=2^m\Pr[Y=r]\), the density of \(Y\) relative to \(\U_m\). Its value tells us how much more or less likely \(r\) is after completion than under the uniform law. The entropy lost from the uniform value \(m\) satisfies
\begin{equation}\label{eq:dens}
        m-H(Y)=\E_{\U_m}[g\log_2 g]\le\log_2\E_{\U_m}[g^2].
\end{equation}
Substitution gives the identity. For the inequality, the middle expression is \(\E_Y\log_2 g\). Apply Jensen's inequality to the concave logarithm and use \(\E_Y g=\E_{\U_m}g^2\). We write \(\ln\) for the natural logarithm.

\subsection{From an entropy gap to a public-string proof}

The input to \emph{Entropy Approximation} is a circuit sampling \(X\) on uniform input bits and a positive integer \(t\). The YES promise is \(H(X)>t+1\), and the NO promise is \(H(X)<t-1\). Goldreich, Sahai and Vadhan proved that this problem is complete for public-string noninteractive statistical zero knowledge, denoted \(\NI\) \cite[full version, Definition~1.2 and Theorem~1.3]{gsv}. Thus it belongs to \(\NI\), and every problem in \(\NI\) reduces to it by a polynomial-time map preserving YES and NO. We will use both directions.

For \(s=1/3\), the upper bound in \eqref{eq:no} is \(m-\log_2 3+\log_2(1+3\cdot2^{-m})\). We call \(H(Y)-(m-\log_2 3)\) the \emph{entropy margin}. Suppose we can guarantee a margin of at least \(\Delta>0\). Return \(L\) independent copies of \(X_x\) in one circuit, giving entropy \(L H(X_x)\), and take
\begin{equation}\label{eq:cut}
             t=Lm-\lfloor\log_2(3^L)\rfloor+2 .
\end{equation}
The floor is one less than the bit length of \(3^L\), so the threshold can be computed with integer arithmetic. It lies between two and three bits above \(L(m-\log_2 3)\). For polynomially bounded \(L\), the accumulated simulation and fallback errors in the entropy bounds are negligible. Thus \(L\Delta\ge4+\xi\) for a fixed \(\xi>0\) suffices for both strict promises for all sufficiently large \(n\). The finitely many smaller inputs can be mapped to fixed instances of the correct type.

For the converse, start with a public-string proof. One fixed rule opens the entire hidden tape, and the verifier rejects any incomplete opening. The two parties can now use the tape as the public string. To obtain deterministic verification and exponentially small errors, first reduce to Entropy Approximation. In its public-string proof the prover supplies an input on which a prescribed circuit outputs the public string. The verifier checks this equality deterministically. The error parameter can be set using the original input length even if the reduction shortens the input \cite[full version, Lemma~3.1 and Proposition~3.3]{gsv}.

\section{Four privately chosen opening rules}\label{sec:four}

If we choose a tree independently of the tape and follow it, the unread bits at a leaf are still fair. A private choice can favor some tapes in that leaf, and conditioning on acceptance can favor them further. Fair completion redistributes the accepted probability mass uniformly within the leaf. We must bound how much mass several trees can send to the same tapes.

\begin{theorem}\label{th:four}
A promise problem has a hidden-bits statistical zero-knowledge proof with at most four honest opening rules, completeness at least \(2/3\), and soundness at most \(1/3\) if and only if it belongs to public-string \(\NI\). The rules may overlap arbitrarily. On every YES input the fair completion \(Y\) of an accepted honest transcript satisfies
\[
                     H(Y)\ge m-\log_2 3+\frac1{48\ln2}.
\]
\end{theorem}

\paragraph{Where the accepted mass goes.}
Fix a YES input and a valid witness when one is used. Unless indicated otherwise, expectations in this section are over the original product law of the family coins \(U\) and the uniform tape \(R\). For \(1\le i\le k\), let \(a_i(u,r)\) be the probability, given \(U=u,R=r\), that the prover chooses tree \(i\) and the verifier accepts. For an unused index duplicate any tree in the family and set \(a_i=0\). Then \(a=\sum_i a_i\) is the conditional acceptance probability, \(0\le a\le1\), and \(c=\E a\) is the overall acceptance probability.

For fixed \(u\), let \(P_i h\) replace \(h(u,r)\) by its average over the tapes in the same leaf of tree \(i\) as \(r\). For \(c>0\), put
\[
              b_i=P_i a_i,\qquad f=\sum_i b_i,\qquad g=f/c .
\]
On a leaf of size \(d\), each input tape sends \(1/d\) of its accepted mass for tree \(i\) to each tape in the leaf. This gives \(b_i\) after redistribution. Summing over trees and dividing by \(c\) gives the density \(g\) of the pair consisting of the family coins and the completed tape, conditional on acceptance. The reference law is still the original product law. In particular, the density of \(Y\) alone is \(g_R(r)=\E_U g(U,r)\). We average over the original coins here because \(g\) already accounts for any change in their law upon acceptance.

The second moment of \(g\) controls the entropy loss in \eqref{eq:dens}. We will also use the ratio \(a/g\). It is large where honest acceptance is likely but completion leaves little mass.

\begin{lemma}\label{lem:two-estimates}
For \(k\ge1\) trees and \(c>0\),
\[
 \E g^2\le 1+\tfrac14\bigl(\sqrt{k/c-1}+\sqrt{1/c-1}\bigr)^2,
 \qquad \E[a/g]\le kc .
\]
A ratio with numerator and denominator both zero is assigned value zero.
\end{lemma}
\begin{proof}
Use the inner product \(\langle h,z\rangle=\E[hz]\) and norm \(\|h\|_2=(\E h^2)^{1/2}\). Averaging over leaves is an orthogonal projection. Indeed, \(P_i h\) is constant on each leaf at fixed \(u\), and \(h-P_i h\) has mean zero on every such leaf. If \(I\) denotes the identity, \(P_i-I/2\) acts by \(1/2\) on the leaf-constant functions and by \(-1/2\) on their orthogonal complement. It therefore halves the norm of every function.

This shift lets us use the bound \(a\le1\) on the sum as well as the separate bounds \(a_i\le1\). Write \(a'_i=a_i-\E a_i\). Since each \(P_i\) fixes constants,
\[
         f-c=\sum_i(P_i-I/2)a'_i+(a-c)/2 .
\]
For the first term, \(a_i^2\le a_i\) and the \(k\) means sum to \(c\). Hence
\[
   \sum_i\|a'_i\|_2^2
    =\sum_i\{\E a_i^2-(\E a_i)^2\}\le c-c^2/k .
\]
Cauchy--Schwarz gives \(\sum_i\|a'_i\|_2\le\sqrt{kc-c^2}\). For the other term, \(a^2\le a\) gives \(\|a-c\|_2\le\sqrt{c-c^2}\). The triangle inequality now bounds \(\|f-c\|_2\) by half the sum of these two square roots. Divide by \(c\) and use \(\E g^2=1+\|g-1\|_2^2\).

For the reciprocal estimate, consider a leaf of tree \(i\). If \(b_i=0\), nonnegativity forces \(a_i=0\) there almost surely. Otherwise \(a_i/b_i\) has leaf average one. Since \(f\ge b_i\), summing over the trees gives
\[
             \E[a/g]=c\sum_i\E[a_i/f]\le c\sum_i\Pr[b_i>0]\le kc .\qedhere
\]
\end{proof}

For \(k=3\) and \(c\ge2/3\), the first estimate is at most \(A=2+\sqrt7/4<3\). Averaging out \(U\) can only decrease the second moment, so \eqref{eq:dens} gives an entropy margin of at least \(\log_2(3/A)\), about \(0.173\) bits. For example, 32 independent samples with threshold \(32m-48\) give both strict unit margins for large \(n\). At \(k=4\) and \(c=2/3\), the bound on the second moment exceeds three. We use the reciprocal estimate to bound the entropy loss directly.

\begin{proof}[Proof of Theorem~\ref{th:four}]
We may take \(c=2/3\) in the estimates. If \(c>2/3\), multiply every \(a_i\) by \((2/3)/c\). This scales \(f\) and its mean by the same factor, leaving \(g\) and \(g_R\) unchanged. The sampler needs no estimate of \(c\). With \(k=4\), Lemma~\ref{lem:two-estimates} gives
\[
             \E g^2\le\frac{19}{8}+\frac{\sqrt{10}}4<\frac{19}{6},
             \qquad \E[a/g]\le\frac83 .
\]
By \eqref{eq:dens}, an entropy margin amounts to a negative upper bound on \(\E_{\U_m}[g_R\ln(g_R/3)]\). We first work on the joint space. For \(x>0\) and \(0\le w\le1\), we have
\begin{equation}\label{eq:majorant}
 x\ln(x/3)\le -\frac{15x}{32}+\frac{x^2}{4}
                         -\frac{51w}{64}+\frac{9w}{128x}.
\end{equation}
Set both sides to zero at \(x=w=0\). Appendix~\ref{app:scalar} proves the inequality. With \(x=g\) and \(w=a\), the right side involves just the two moments we have bounded and the two means we know.

Where \(g=0\), every \(b_i\) vanishes, so \(a=0\) almost surely. We can therefore average \eqref{eq:majorant} over the whole space. The linear and reciprocal terms contribute at most
\[
 -\frac{15}{32}\cdot1-\frac{51}{64}\cdot\frac23
       +\frac9{128}\cdot\frac83=-\frac{13}{16}.
\]
Together with the second-moment estimate this gives
\[
       \E[g\ln(g/3)]\le \tfrac14\E g^2-\tfrac{13}{16}<-\tfrac1{48}.
\]
By convexity of \(x\ln(x/3)\), averaging over \(U\) gives the same upper bound for \(\E_{\U_m}[g_R\ln(g_R/3)]\). Dividing by \(\ln2\) and applying \eqref{eq:dens} proves the entropy bound. With \(L=256\), the guaranteed margin \(L/(48\ln2)\) exceeds seven bits. The reduction and the full-opening converse of Section~\ref{sec:test} now give the class equality.
\end{proof}

\section{Many rules with shared positions}\label{sec:groups}

Two trees may read many of the same bits without interfering with the entropy estimate. If every path in every tree opens a block of positions, we can fix its contents before analyzing the leaves. A bit that some paths leave hidden requires more care. We allow one such shared bit. A tree may, for example, read a bit reserved for it and query the shared bit only if the first answer is one.

\begin{theorem}\label{th:shared}
Fix \(k\ge1\). Given the input, witness and tape-independent coins, let \(Z\) be a set of compulsory positions, \(B\) the bit at one additional position, and \(D_1,\ldots,D_k\) disjoint sets of remaining positions. Every path in tree \(i\) opens \(Z\), may query \(B\) at any time, and otherwise queries only \(D_i\). The set \(Z\) and any \(D_i\) may be empty. If honest acceptance has probability \(c>0\), the tape density \(g_R\) of the accepted fair completion satisfies
\[
                              \E_{\U_m}g_R^2\le 2/c-1/k .
\]
For polynomially bounded \(k\), completeness at least \(2/3\) and soundness at most \(1/3\), these protocols characterize public-string \(\NI\).
\end{theorem}
\begin{proof}
Fix the family coins and the bits in \(Z\). Each leaf already specifies the block contents. Conditioning on them therefore leaves the averages \(b_i=P_i a_i\) unchanged. Until we average over the fixed data, all expectations are conditional on them. The sign \(S=(-1)^B\) takes each of its two values with probability \(1/2\). The bits in the private groups \(D_i\) are independent across groups and independent of \(S\).

Keep \(a=\sum_i a_i\) and \(f=\sum_i b_i\) from Section~\ref{sec:four}. Write \(q\) for the conditional probability of acceptance and \(p_i\) for the contribution from tree \(i\). To isolate the dependence on \(B\), also record the signed means \(t_i\), their sum \(t\), and the quantity \(d\) given by
\[
 q=\E a,\quad p_i=\E b_i,\quad t_i=\E[Sb_i],\quad
 t=\sum_i t_i,\quad d=q-\sum_i\E b_i^2 .
\]
Here \(\E b_i=\E a_i\), so \(\sum_i p_i=q\) and \(d=\sum_i\E[b_i(1-b_i)]\ge0\).

The choice probabilities \(a_i\) may depend on the entire tape. After leaf averaging, \(b_i\) depends only on \(S\) and the bits in \(D_i\). Thus, given \(S\), the \(b_i\) are independent, and their conditional means are \(p_i+St_i\). For \(i\ne j\) this gives \(\E[b_i b_j]=p_i p_j+t_i t_j\). Expanding \(f^2\), we obtain
\begin{equation}\label{eq:cross}
             \E f^2=q-d+q^2+t^2-\sum_i(p_i^2+t_i^2).
\end{equation}
The term \(t^2\) is the extra contribution we must control. We show that \(t^2-d\le q(1-q)\).

First, a leaf that queries \(B\) fixes \(S\), whereas a leaf that skips \(B\) leaves it fair. Thus \(P_i S\) is \(S\) in the first case and zero in the second. Moving the projection from \(a_i\) to \(S\) in the inner product gives
\[
 t=\E\!\left[S\sum_i a_i\mathbf1_{\{\text{tree }i\text{ queries }B\}}\right].
\]
The sum multiplying \(S\) lies between zero and \(a\), so \(|t|\le q\). It is also at most one, and either sign has probability \(1/2\). Hence \(|t|\le1/2\).

Second, if \(d\) is small then \(f\) stays close to \(a\) on average. Indeed, for \(0\le x,y\le1\),
\[
                    |x-y|\le x(1-y)+(1-x)y.
\]
On a leaf of tree \(i\), set \(x=a_i\) and \(y=b_i\). The right side has leaf average \(2b_i(1-b_i)\). Summing gives \(\E|f-a|\le2d\). Since \(\E S=0\), we also have \(|\E[Sa]|=|\E[S(a-1)]|\le1-q\). It follows that \(|t|=|\E[Sf]|\le1-q+2d\).

If \(q\le1/2\), the first bound gives \(t^2\le q^2\le q(1-q)\). If \(q\ge1/2\), combine the two bounds to get
\[
           t^2\le |t|/2\le(1-q)/2+d\le q(1-q)+d .
\]
In both cases, substituting \(t^2-d\le q(1-q)\) in \eqref{eq:cross} and using \(\sum_i p_i^2\ge q^2/k\) gives \(\E f^2\le2q-q^2/k\).

Now average over the family coins and the common block. We have \(\E q=c\) and \(\E q^2\ge c^2\). Dividing by \(c^2\) gives \(\E g^2\le 2/c-1/k\) on the product space. Averaging out the coins can only decrease the second moment, which proves the claim for \(g_R\).

For \(c\ge2/3\) the bound is at most \(3-1/k\). By \eqref{eq:dens} the entropy margin is at least
\[
            -\log_2(1-1/(3k))\ \ge\ 1/(3k\ln2).
\]
Let \(K(n)\ge k\) be a fixed integer-valued polynomial upper bound for the protocol. Taking \(L=16K(n)\) in \eqref{eq:cut} gives both strict unit margins while keeping the accumulated entropy error negligible. The single tree that opens the whole tape has the required form, which proves the converse.
\end{proof}

When the trees are fixed and \(Z\) is empty, the conditional acceptance probability \(q\) never varies. We can then sharpen the estimate on \(t^2-d\).

\begin{corollary}\label{cor:constant}
At completeness at least \(2/3\), fixed trees with empty compulsory block and one optional shared bit have entropy margin at least \(\log_2(24/23)\), independently of \(k\). The selector may use private randomness.
\end{corollary}
\begin{proof}
Scale the accepted mass to \(c=2/3\) as in Theorem~\ref{th:four}. Now \(q=c\). For \(v=|t|\) we have \(v\le1/2\) and \(d\ge\max\{0,(v-1/3)/2\}\). Thus \(t^2-d\) is at most \(v^2-\max\{0,(v-1/3)/2\}\). This function is convex on each of \([0,1/3]\) and \([1/3,1/2]\), and its values at the three endpoints are \(0,1/9,1/6\). Dropping the final nonpositive sum in \eqref{eq:cross} gives
\[
                 \E g_R^2\le(c+c^2+1/6)/c^2=23/8 .
\]
The claim follows from \eqref{eq:dens}.
\end{proof}

\subsection{A bound in terms of the leaf partitions}\label{sec:operator}

When several shared bits are optional, it helps to ask which functions of the tape each tree can determine. Fix the family coins \(u\). Write \(P_{i,u}\) for averaging over leaves of tree \(i\) and \(P_0\) for averaging over the whole tape. A function is determined by the leaf precisely when it is constant there. Subtracting the constant part, \(Q_{i,u}=P_{i,u}-P_0\) projects orthogonally onto the mean-zero functions determined by tree \(i\).

A mean-zero function determined by several trees survives each of their projections. To measure this overlap, use the operator norm, the largest ratio of output norm to input norm over nonzero functions in the uniform tape law. Put
\[
                      \Lambda=\sup_u\left\|\sum_i Q_{i,u}\right\|_{2\to2},
\]
where \(u\) ranges over supported coin outcomes.

\begin{proposition}\label{prop:overlap}
For honest acceptance \(c>0\), \(\E_{\U_m}g_R^2\le1+\Lambda(1/c-1/k)\). At completeness at least \(2/3\) and soundness at most \(1/3\), a fixed bound \(\Lambda\le\lambda<4/3\) on every YES instance suffices for membership in \(\NI\). The endpoint \(\Lambda\le4/3\) suffices for polynomially bounded \(k\). A single full-opening tree has \(\Lambda\le1\), giving the converse for any allowed bound of at least one.
\end{proposition}
\begin{proof}
Let \(p_i(u)=\E_R a_i(u,R)\). The constant parts sum to \(c\) after averaging over \(U\), so
\[
 cg_R-c=\E_U\sum_i Q_{i,U}\bigl(a_i(U,\cdot)-p_i(U)\bigr).
\]
For each \(u\) and any functions \(h_i\) on tapes, we claim that
\[
            \left\|\sum_i Q_{i,u} h_i\right\|_2^2\le\Lambda\sum_i\|h_i\|_2^2 .
\]
To see this, take the inner product of the sum with a unit vector \(z\). Move each projection to \(z\) and apply Cauchy--Schwarz. The square of the inner product is at most \(\sum_i\|h_i\|_2^2\) times
\[
             \sum_i\|Q_{i,u}z\|_2^2
               =\left\langle z,\sum_i Q_{i,u}z\right\rangle\le\Lambda .
\]
Maximizing over \(z\) proves the claim.

Apply the bound with \(h_i=a_i(u,\cdot)-p_i(u)\) and average over \(U\) by convexity. Since \(a_i^2\le a_i\), the sum of the variances, averaged over the coins, is at most \(c-\E_U\sum_i p_i(u)^2\le c-c^2/k\). Dividing by \(c^2\) gives \(\|g_R-1\|_2^2\le\Lambda(1/c-1/k)\), as required.

At \(c\ge2/3\) and \(\Lambda\le\lambda<4/3\), the second moment is at most \(1+3\lambda/2<3\), giving a constant entropy margin. At the endpoint, retaining the term involving \(k\) gives the bound \(3-4/(3k)\), hence a margin of at least \(4/(9k\ln2)\). The repetitions in Theorem~\ref{th:shared} suffice in this case. For a single full-opening tree the only projection is \(I-P_0\), of norm at most one.
\end{proof}

For disjoint groups with no shared positions, mean-zero functions of different groups are orthogonal. Thus \(\Lambda\le1\), and \(c\ge2/3\) gives \(\E g_R^2\le5/2-1/k\) even when the choice of group uses the entire tape.

For an example with overlap, take \(k\ge2\) disjoint groups of \(d\ge1\) bits each and one shared bit \(B\). Tree \(i\) opens its group and queries \(B\) exactly when all its group bits are one. Call this event \(E_i\), of probability \(p=2^{-d}\). Only one group assignment splits into two leaves according to \(B\). Thus, in addition to the mean-zero functions of its group, tree \(i\) determines just one further orthogonal direction,
\[
                       v_i=\mathbf1_{E_i}(-1)^B/\sqrt p .
\]
These vectors have unit norm and are orthogonal to every function of the groups alone. For \(i\ne j\), \(\langle v_i,v_j\rangle=\Pr(E_i\cap E_j)/p=p\).

Let \(V\) have columns \(v_i\) in orthonormal coordinates. Their matrix of inner products is \(V^{\mathsf T}V=(1-p)I+p\mathbf1\mathbf1^{\mathsf T}\), where \(\mathbf1\) is the all-ones column. Its largest eigenvalue, attained on \(\mathbf1\), is \(1+(k-1)p\). The sum of the projections in these directions is \(VV^{\mathsf T}\), which has the same nonzero eigenvalues. The group subspaces contribute norm one on their orthogonal sum, so \(\Lambda=1+(k-1)p\).

If \(2^d\ge6(k-1)\), then \(\Lambda\le7/6\). At \(c\ge2/3\), the second moment is at most \(11/4\) and the entropy margin is at least \(\log_2(12/11)\). This estimate uses how rarely the trees query \(B\). Theorem~\ref{th:shared} also applies when they query it frequently.

\section{When fair completion reverses the entropy comparison}\label{sec:reversal}

The two-bit example in the introduction biases one completed bit toward zero. To repeat that bias we need only decide, for each data bit, whether to open it or leave it for completion. Six such decisions suffice to reverse the entropy comparison.

\begin{proposition}\label{prop:reverse}
There is a protocol with 64 fixed opening rules on YES, completeness \(43/64\), soundness \(21/64\), and a simulator exact on YES, for which accepted fair completions from that simulator have higher entropy on NO than on YES. The difference is approximately \(0.0984\) bits.
\end{proposition}
\begin{proof}
A public input bit specifies whether the instance is YES or NO. The tape contains six fair data bits and an independent six-bit tag, read as an integer from 0 to 63. Each of the \(2^6\) rules opens the tag and one fixed subset of the data positions. The certificate is empty.

On YES the prover chooses the subset of positions whose data bits are zero. The verifier accepts a well-formed opening containing the entire tag if its value is below 43. On NO the verifier requires the entire tag, all six data bits and a tag value below 21. Thus the honest prover succeeds with probability \(43/64\) on YES, and the best unrestricted prover succeeds with probability \(21/64\) on NO. The simulator draws a fresh tape. It follows the honest rule on YES and opens everything on NO.

Acceptance depends only on the tag in both simulations. On YES each original zero survives, while each original one is replaced by an independent fair bit. The six completed bits are therefore independent and each is one with probability \(1/4\). The accepted tag is uniform on 43 values and independent of the data. On NO the data remain fair and the accepted tag is uniform on 21 values. Subtracting the YES entropy from the NO entropy gives
\[
        (\log_2 21+6)-(\log_2 43+6h_2(1/4))
                  =6[1-h_2(1/4)]-\log_2(43/21)>0 .
\]
For an exact sign check, \(1-h_2(1/4)=\tfrac34\log_2 3-1\), and clearing the logarithms gives \(3^9\,21^2>2^{12}\,43^2\).

For longer inputs, ignore all but the first input bit and add unused fair tape positions. These positions add equally to the two conditional entropies. Since acceptance stays bounded away from zero in both cases, exhaustion of the \(n+1\) trials in Section~\ref{sec:test} changes either entropy by a negligible amount. The bounded sampler therefore has the same reversal for all sufficiently large lengths.
\end{proof}

The public input bit already decides the problem. The reversal concerns fair completion with this simulator and gives no separation of proof classes. Since \(21/64<1/3\), even the higher of the two conditional entropies is below \(m-\log_2 3\). Thus, if \(k\) is the least number of rules for which a uniform positive entropy margin can fail at completeness \(2/3\) and soundness \(1/3\), Theorem~\ref{th:four} and Proposition~\ref{prop:reverse} give \(5\le k\le64\).

\paragraph{What the two moment bounds leave open.}
At five rules we can already see a limitation of Lemma~\ref{lem:two-estimates}. Consider the following abstract joint law of \(g\) and \(a\), with \(0/0=0\) as in the lemma.
\[
\begin{array}{c|ccc}
(g,a)&(0,0)&(2/15,1)&(34/9,1)\\ \hline
\text{probability}&1/3&5/12&1/4 .
\end{array}
\]
The means are \(\E g=1\) and \(\E a=2/3\). Direct calculation gives
\[
       \E[a/g]=217/68<10/3,\qquad
       \E g^2=1448/405<(11+\sqrt{13})/4.
\]
Both estimates of the lemma hold at \(k=5,c=2/3\). Yet the two positive values of \(g\) carry masses \(1/18\) and \(17/18\) after weighting by \(g\). Hence \(\E[g\log_2 g]>\log_2 3\) is equivalent to \(2\cdot34^{17}>15\cdot9^{17}\cdot3^{18}\), which holds. The two bounds alone cannot settle the five-rule case. It remains open whether five actual opening trees can produce an entropy deficit exceeding \(\log_2 3\).

\section{Reproducing the choice of positions}\label{sec:public}

When the prover in the two-bit example opens position 2, the missing first bit must be one. A sampler that knows the selection rule can put that bit back. In general the information in the choice of positions is probabilistic. To use it, we need to reproduce the choice on a proposed tape.

Call a randomized polynomial-time algorithm \(D\) a \emph{public selector} if, for every YES input \(x\) and every tape \(r\), the law of \(D(x,r,u)\) over fresh coins \(u\) is the honest law of \(J\) given \(R=r\). The same algorithm must work for every valid witness. It need only reproduce the choice of positions. The certificate may depend on the witness and on bits outside \(J\).

For an opening \(v=(J,b)\), write \(C_v=\{r:r_J=b\}\). Draw a candidate \(r'\) uniformly from \(C_v\), as in fair completion. Draw fresh coins \(u'\) and keep \(r'\) only if \(D(x,r',u')=J\). Repeat independently until a trial succeeds. This rejection procedure samples the \emph{posterior} law of the tape, meaning its conditional law given the opening.

Let \(\alpha_v\) be the success probability of one trial. Write \(\Pr[v]\) for the probability of the opening in an honest run before testing acceptance. To measure the cost of resampling, put
\[
              K_x=\sum_{v=(J,b):\,\Pr[v]>0}2^{-|J|},
\]
where the sum includes each opening of positive probability once. A fresh uniform tape lies in \(C_v\) with probability \(2^{-|J|}\). Thus \(K_x\) counts, in expectation, how many supported openings are compatible with that tape.

\begin{lemma}\label{lem:posterior}
For each supported \(v\), a successful trial has the honest conditional law of the tape given \(v\). Averaged over honest openings, the expected number of trials until success is \(K_x\). The probability that all of \(T\ge1\) trials fail is at most \(K_x/(T+1)\) under the same averaging.
\end{lemma}
\begin{proof}
For \(r'\in C_v\), the chance of keeping the candidate is the honest probability of choosing \(J\) on \(r'\). By Bayes' rule, weighting the uniform law on \(C_v\) by these probabilities and normalizing gives the law of \(R\) given \(v\). Also \(\Pr[v]=2^{-|J|}\alpha_v\). In particular, \(\alpha_v>0\) on the support. The mean number of trials at \(v\) is \(1/\alpha_v\), so its contribution to the overall mean is exactly \(2^{-|J|}\).

With a cap of \(T\) trials, the corresponding contribution to the failure probability is \(2^{-|J|}\alpha_v(1-\alpha_v)^T\). Summing and using \(\alpha(1-\alpha)^T\le1/(T+1)\) for \(0\le\alpha\le1\) proves the bound.
\end{proof}

For example, take \(j\ge1\) independent copies of the two-bit experiment. If \(d\) pairs opened their second position, a trial must guess a one in each of the \(d\) missing first positions. It succeeds with probability \(2^{-d}\). Each pair therefore contributes an independent factor of one or two, equally likely, to the conditional mean \(2^d\). Averaging gives \(K_x=(3/2)^j\), polynomial in the input length for \(j=O(\log n)\).

\begin{theorem}\label{th:public}
Fix \(0<s<c_0<1\). Hidden-bits statistical zero-knowledge proofs with completeness at least \(c_0\), soundness at most \(s\), a public selector, and a fixed polynomial upper bound on \(K_x\) on YES characterize public-string \(\NI\). In particular the bound on \(K_x\) holds when every honest opening on \(x\) comes from a fixed family of polynomially many trees.
\end{theorem}
\begin{proof}
For one fixed tree the sets \(C_v\) of its leaves partition the tape space, so their weights \(2^{-|J|}\) sum to one. Taking the union over \(k\) fixed trees gives \(K_x\le k\). If coins choose the family, the union must include every supported coin outcome. Counting the trees separately for each outcome need not bound the size of that union.

First consider an honest run followed, on acceptance, by resampling without a cap. The certificate can depend on hidden bits, so the law given the opening alone may differ from the law given both the opening and acceptance. We need only an upper bound on the probability of each resampled tape.

Let \(a(v)\) be the honest probability of acceptance given \(v\). Since the resampling uses only \(v\) and fresh coins, the probability of accepting and returning a member of a tape set \(E\) is
\[
        \sum_v\Pr[v]a(v)\Pr[R\in E\mid v]\le\Pr[R\in E].
\]
The inequality follows by replacing \(a(v)\) by one and averaging the conditional laws. Dividing by the acceptance probability shows that each tape has conditional mass at most \(2^{-m}/c_0\). Its negative log probability is therefore at least \(m+\log_2 c_0\), and so is the entropy.

For the circuit, take the first well-formed accepted transcript in \(n+1\) independent simulator trials. On its opening allow at most
\[
                        T=\lceil P(n)(m+n+1)^3\rceil
\]
resampling trials, where \(P(n)\) is a fixed polynomial upper bound on \(K_x\). Return \(0^m\) if either stage exhausts its trials. Conditioning on honest acceptance increases the failure bound of Lemma~\ref{lem:posterior} by at most a factor \(1/c_0\). Thus the cap changes the ideal law by at most \(K_x/[c_0(T+1)]\) in variation. Even after multiplication by \(m\) this tends to zero, so the entropy error is \(o(1)\). Simulation and exhaustion in the first stage add negligible error by Section~\ref{sec:test}.

On NO, any successful trial still returns a tape compatible with an accepting transcript, so \eqref{eq:no} applies. The limiting gap between the YES lower bound and the NO upper bound is \(\log_2(c_0/s)>0\). Choose a rational number strictly between \(\log_2 s\) and \(\log_2 c_0\), add it to \(m\), and multiply by a sufficiently large constant number of independent copies. Rounding to an integer then leaves both strict unit margins. Conversely, a full-opening rule has a public selector and \(K_x=1\).
\end{proof}

\subsection{Learning the choice from independent transcripts}

Knowing the possible trees gives less information than knowing how the prover selects among them. Suppose a procedure receives a public family of trees, one designated honest transcript and at most \(Q\ge0\) further independent honest transcripts. It must output a tape agreeing with the designated opening. It may use unlimited computation and fresh coins. Its only access to the private selector is through these samples.

\begin{proposition}\label{prop:samples}
For every such procedure and integers \(h,j\ge1\), there is a selector among \(2^j\) public trees on \(m=h+2j\) bits for which the returned tape has entropy at most
\[
              m-j[1-h_2(3/4-\rho/4)],\qquad \rho=\min\{1,Q2^{-h}\}.
\]
For \(h=n,\ j=\lceil\log_2(n+2)\rceil\) and polynomial \(Q\), the entropy deficit is \(\Omega(\log n)\), although a tree index takes only \(j\) bits.
\end{proposition}
\begin{proof}
Always open an \(h\)-bit word \(z\), called the \emph{anchor}. The rest of the tape consists of \(j\) independent pairs of fair bits \((X_i,Z_i)\), independent of the anchor. Each of the \(2^j\) public trees specifies which member of each pair to open. To choose among them, use a private table with one bit \(a_i(z)\) for each anchor \(z\) and \(1\le i\le j\). Open \(X_i\) if \(X_i=a_i(z)\), and \(Z_i\) otherwise. The certificate is empty and every transcript is accepted.

We first draw all table entries independently and fairly, using the same table for every transcript. Generate all \(Q\) extra transcripts in advance, even if the procedure stops early. By a union bound, the chance that any extra anchor equals the designated one is at most \(\rho\).

When \(X_i\) is opened, the returned first bit in pair \(i\) must equal \(a_i(z)\). Suppose instead that \(Z_i\) is opened and no extra anchor matches. The procedure learns that \(X_i\ne a_i(z)\), an event of probability \(1/2\) for either value of the entry. The visible \(Z_i\), the other pairs and the extra transcripts give no further information about that entry. It is still fair given the procedure's observations, so the returned first bit agrees with it with probability \(1/2\). Whether \(X_i\) was opened is independent of the extra anchors. Thus, averaging over tables, transcripts and procedure coins, the probability of agreement is at least
\[
                      \frac12+\frac{1-\rho}{4}=\frac34-\frac{\rho}{4}.
\]

Now fix the table and the designated anchor. If \(p_i\) is the conditional probability of agreement, the returned first bit has entropy \(h_2(p_i)\), since \(a_i(z)\) is fixed. Average over anchors and tables. By concavity,
\[
             \E h_2(p_i)\le h_2(\E p_i)\le h_2(3/4-\rho/4),
\]
where the second inequality uses that \(h_2\) decreases on \([1/2,1]\). The output contains the anchor itself, of entropy \(h\). Conditional on it, subadditivity bounds the entropy of the pairs by the sum of the individual bit entropies, with at most one bit for each second position. The average of the output entropies for the fixed tables is therefore at most \(h+j+jh_2(3/4-\rho/4)\). At least one table attains this bound or less. It may depend on the procedure and the input length.

For the stated \(h,j\) and polynomial \(Q\), \(\rho\) tends to zero, so the loss per pair is bounded below by a positive constant. This gives the logarithmic deficit.
\end{proof}

\section{The information used to choose an opening}\label{sec:advice}

The number of available trees can overstate how much information about the tape the prover uses to choose one. A single fixed tree, for example, may give many different openings without any private choice. We now charge the prover for the information about the tape used to specify the tree.

Let \(W\) include all the advice and coins that determine the opening tree. Once \(W=w\) is fixed, the tree can read a bit only by opening it. The certificate may still use the entire tape. We measure the cost of the choice by the \emph{mutual information}
\[
                       \MI(R;W)=H(R)-H(R\mid W),
\]
the average reduction, in bits, in uncertainty about the tape upon learning \(W\).

For example, suppose the advice encoder and the tree share coins \(U\) independent of the tape, and the encoder sends \(A\). With \(W=(A,U)\) the cost is \(\MI(R;A\mid U)\), the mutual information averaged over the coin values. Including \(U\) accounts for advice that can be interpreted only with those coins. If \(A\) is an index in \(\{1,\ldots,k\}\), the cost is at most \(H(A\mid U)\le\log_2 k\).

Fair completion with a fixed tree preserves the uniform tape law. This gives a way to compare the entropy lost in completion with the information used to choose the tree. We also need the comparison after conditioning on an event such as acceptance.

\begin{lemma}\label{lem:advice}
Let \(Y_0\) be the fair completion before conditioning on acceptance. For any event with indicator \(F\) determined before completion and \(c=\Pr[F=1]>0\),
\[
 m-H(Y_0)\le\MI(R;W),\qquad
 c\,[m-H(Y_0\mid F=1)]\le\MI(R;W)+h_2(c).
\]
\end{lemma}
\begin{proof}
For a fixed \(w\), let \(K_w\) follow the tree on its input tape and replace all unread bits by fresh fair bits. A uniform tape is uniform within each leaf, so \(K_w\) sends \(\U_m\) to itself. Compare two experiments. The first starts with the actual pair \((R,W)\). The second draws \(W\) from the same marginal law and supplies a uniform tape independent of \(W\). Both apply \(K_w\) and discard \(w\). The respective outputs have laws \(Y_0\) and \(\U_m\).

We measure the difference between discrete laws \(P,Q\) by their \emph{relative entropy}
\[
                   \KL(P\Vert Q)=\sum_zP(z)\log_2\frac{P(z)}{Q(z)} .
\]
Terms of zero \(P\)-mass contribute zero. Positive \(P\)-mass at a point of zero \(Q\)-mass gives infinite divergence. The data-processing inequality says that applying the same randomized operation to both laws cannot increase their relative entropy. Here the input divergence is \(\MI(R;W)\), and the output divergence is \(m-H(Y_0)\). This proves the first inequality.

For the second, include the flag \(F\) in both experiments. Compare the true law of \((R,W,F)\) with the product of \(\U_m\) and the joint law of \((W,F)\). Apply \(K_w\) as before, keeping \(F\) in the output. By the chain rule, the input divergence is
\[
             \MI(R;W,F)=\MI(R;W)+\MI(R;F\mid W)
                        \le\MI(R;W)+h_2(c).
\]
In the second experiment the output tape is uniform for every value of \(F\). Thus the output divergence is the average over \(f\) of \(m-H(Y_0\mid F=f)\). Retaining just the nonnegative contribution from \(f=1\) gives the bound.
\end{proof}

A logarithmic cost can now be compared with the NO entropy deficit. For this application we need soundness small enough that the latter deficit grows faster than \(\log n\).

\begin{theorem}\label{th:advice}
Suppose a hidden-bits statistical zero-knowledge proof has completeness at least \(2/3\), negligible soundness \(s(n)\), and \(\MI(R;W)\le b(n)\) on every honest YES input for a fixed \(b(n)=O(\log(n+2))\). These protocols characterize public-string \(\NI\).
\end{theorem}
\begin{proof}
Let \(F\) indicate acceptance. Since \(c\ge2/3\) and \(h_2(c)\le1\), Lemma~\ref{lem:advice} and Section~\ref{sec:test} give
\[
 \begin{aligned}
   H(X_x)&\ge m-\tfrac32(b(n)+1)-o(1) &&\text{on YES},\\
   H(X_x)&\le m+\log_2(s(n)+2^{-m})   &&\text{on NO}.
 \end{aligned}
\]
Choose an integer \(K\ge1\) so that \(B(n)=K\lceil\log_2(n+2)\rceil\ge b(n)\) for all large \(n\). The integer threshold \(m-2B(n)-4\) lies more than one bit below the YES bound. Since \(m\ge n\) and \(s(n)\) is negligible, the NO deficit grows faster than any fixed multiple of \(\log(n+2)\). Hence the threshold is also more than one bit above the NO bound for all sufficiently large \(n\). Conversely, a public-string proof with negligible errors uses one fixed full-opening rule and constant \(W\).
\end{proof}

At zero cost, the first inequality of Lemma~\ref{lem:advice} makes \(Y_0\) exactly uniform. After conditioning on acceptance of probability \(c\), each tape has mass at most \(2^{-m}/c\). Thus even at completeness \(2/3\) and soundness \(1/3\) the ideal entropy margin is at least \(\log_2(3c)\ge1\) bit. Five independent outputs suffice in \eqref{eq:cut}.

\paragraph{Private verifier coins.}
The inclusion in Theorem~\ref{th:advice} still holds if the verifier draws independent private coins after receiving the transcript. A single acceptance could now be a rare outcome on the verifier's coins. We replace that test by one that estimates the probability of acceptance.

For a well-formed transcript \(\tau\), let \(p(\tau)\) be its acceptance probability over the verifier's coins. Run the verifier independently \(n+1\) times on \(\tau\) and retain it if the fraction of acceptances is at least \(3/8\). Either discarding a transcript with \(p(\tau)\ge1/2\) or retaining one with \(p(\tau)<1/4\) requires a deviation of at least \(1/8\) in the relevant direction. The one-sided Hoeffding bound for independent bits gives probability at most \(\exp(-(n+1)/32)\) in each case.

On YES, \(\E p(\tau)\ge2/3\) implies \(\Pr[p(\tau)\ge1/2]\ge1/3\), since \(p(\tau)\le1\). The filter therefore retains an honest transcript with probability at least \(1/4\) for all large \(n\). Its decision precedes completion, so Lemma~\ref{lem:advice} applies with retention as the event \(F=1\). Filtering up to \(n+1\) independent simulated transcripts and completing the first retained one gives YES entropy at least \(m-4(b(n)+1)-o(1)\).

On NO, consider all tapes compatible with some \(\tau\) having \(p(\tau)\ge1/4\). An unbounded prover could choose such a transcript on each of these tapes and succeed there with probability at least \(1/4\). Their uniform mass is therefore at most \(4s(n)\). The chance of retaining any transcript with smaller \(p(\tau)\) in \(n+1\) attempts is exponentially small. Replacing such outputs by \(0^m\) changes the entropy by \(o(1)\) and confines the output to the indicated set and the fallback atom. This gives a NO upper bound of \(m+\log_2(4s(n)+2^{-m})+o(1)\). As before, a threshold with a sufficiently large logarithmic deficit separates the two bounds.

\section{The cost of choosing positions in a Hamiltonian-cycle proof}\label{sec:cycles}

A directed Hamiltonian cycle visits every vertex exactly once and returns to its start. In a hidden-bits proof that a graph contains such a cycle, the positions the prover leaves unopened can identify a cycle in the setup. We first measure what the opening reveals in an ideal experiment. We then ask how much advice a tree needs to produce the opening when the setup consists of independent fair bits.

In the ideal experiment of Feige, Lapidot and Shamir \cite[preliminary version, Protocol~2.4]{fls}, as described by Katz \cite[pp.~4--5]{katz}, the hidden string is the adjacency matrix of a uniformly random directed cycle \(C\) on \(v\ge2\) labeled vertices. An entry is one exactly when the corresponding directed edge belongs to \(C\). The public graph \(G\) on \(v\) vertices contains a Hamiltonian cycle. The prover relabels \(G\) so that the relabeled graph contains \(C\), sends the relabeling and opens exactly the entries corresponding to missing edges of that graph. Every opened value is zero.

Let \(t(G)\) count the directed Hamiltonian cycles in \(G\), identifying cyclic rotations. Among always successful strategies with the prescribed openings, the least information that the set \(J\) of opened positions reveals about \(C\) is
\begin{equation}\label{eq:idealcycle}
                  \min \MI(C;J)=\log_2\frac{(v-1)!}{t(G)} .
\end{equation}
Indeed, before the opening there are \((v-1)!\) equiprobable cycles. Since \(J\) determines the relabeled graph, at most \(t(G)\) cycles remain possible given \(J\). This proves the lower bound.

To attain it, construct the joint law in the opposite order. Draw a uniform vertex permutation \(\pi\) and, independently, a uniform Hamiltonian cycle \(D'\) in \(G\). Set \(C=\pi(D')\). By symmetry \(C\) is uniform over all labeled cycles. Given \(\pi\), it is uniform over the \(t(G)\) cycles of \(\pi(G)\). All permutations giving the same \(J\) yield the same graph, so this last law is still uniform given \(J\). For the actual experiment, sample \(\pi\) from this joint law conditional on the supplied \(C\). The resulting strategy always succeeds and attains equality. We allow unbounded computation here.

When \(G\) consists of one cycle, \(J\) identifies \(C\) completely. A tree, however, can use its earlier answers to decide what to query next. To turn this observation into a lower bound on advice, we will have to account for those answers.

\subsection{From a hidden cycle to independent fair bits}

We use the sparse array in Goldreich's Construction~4.10.7 \cite{gold}. We specify the row and column order, the common relabeling and the exact unopened set below, since all three matter for the cost of choosing positions.

Let \(v\ge2\) be a power of two and put \(N=v^3\). Each cell of an \(N\)-by-\(N\) array holds a word of \(5\log_2 v\) independent fair bits, independently across cells. A cell represents one if its word is all ones, an event of probability \(p=v^{-5}\). Every other word represents zero. Opening a cell reveals its entire word. The \emph{support} of the array consists of the cells representing one. Call their rows and columns active.

An array is \emph{useful} if it has exactly \(v\) ones, no two share a row or column, and the ones form a single directed cycle when the active rows and active columns are each numbered in increasing order. To specify a useful support, choose the two sets of \(v\) indices and a cycle in these sorted coordinates. Thus the number \(D\) of useful supports and the probability \(g\) of usefulness are
\[
              D=\binom Nv^{\!2}(v-1)!,\qquad
              g=Dp^v(1-p)^{N^2-v}.
\]
Every such support has the same probability \(p^v(1-p)^{N^2-v}\), so the support is uniform given usefulness.

\paragraph{Verification.}
The verifier accepts a full opening exactly when the array is not useful. For a partial opening the certificate specifies rows \(\rho_1<\cdots<\rho_v\) and columns \(\kappa_1<\cdots<\kappa_v\) in \(\{1,\ldots,N\}\), and a permutation \(\pi\) of \(\{1,\ldots,v\}\). Write \(E(G)\) for the directed edges of \(G\). The verifier checks the ranges, the strict ordering and the permutation. It requires the unopened cells to be exactly
\[
            \{(\rho_{\pi(i)},\kappa_{\pi(j)}):(i,j)\in E(G)\}.
\]
All other cells must be fully opened and represent zero.

On a useful array every one must lie in the proposed rows and columns. There are \(v\) distinct active rows and \(v\) distinct active columns, so both proposed sets must be the actual ones. Because the verifier uses the same permutation at both ends of an edge, pulling the hidden cycle back by \(\pi\) gives a Hamiltonian cycle in \(G\).

\paragraph{Honest openings and simulation.}
On a nonuseful array the honest prover opens everything. On a useful array it fixes a witness cycle in \(G\) and chooses a relabeling uniformly among those mapping it to the hidden cycle. It then opens the cells prescribed by the verifier.

To simulate, draw a test array. If it is not useful, reveal it. Otherwise retain its active row and column sets and draw a uniform vertex permutation. To see why this gives the honest joint law, condition on the two sets. The hidden cycle is uniform and each possible image of the witness has the same number of relabelings. Thus every permutation is equally likely.

It remains to fill in the opened cells. Given any support compatible with the permutation and witness, each of these cells represents zero. Their words are independent and uniform among all words except the all-ones word. This product law is the same for each compatible support, so it survives averaging over the support. The simulator can draw the words directly without knowing the witness.

For strict polynomial time, sample the permutation one image at a time from the unused labels. To draw a uniform integer from \(0\) to \(a-1\), try \(\lceil\log_2 a\rceil\) fair bits and reject values at least \(a\). Each trial succeeds with probability at least \(1/2\). The same bound holds when drawing a zero-cell word by rejecting the all-ones word. Cap each draw at \(n+1\) trials, where \(n\) is the input length. The chance of exhausting any of the polynomially many draws is negligible, giving negligible variation error.

\paragraph{The cost of repetition.}
The choice of opening is forced on each useful array when the public graph consists of a single cycle. The following bounds allow the prover to use one tree for all the arrays.

\begin{proposition}\label{prop:cycles}
Run this verifier on \(r\ge1\) independent arrays and require all copies to accept. Its soundness on non-Hamiltonian graphs is \((1-g)^r\). On the YES graph consisting of a single directed cycle, let \(R\) denote the full tape, let \(\mu=rg\), and let \(W\) be the advice that specifies the opening tree. At perfect completeness every strategy satisfies \(\MI(R;W)\ge\mu\log_2 D\). The honest strategy attains a cost of at most \(\mu\log_2D+r h_2(g)\).

If the strategy succeeds with probability at least \(1-\delta\), \(0\le\delta\le1\), then
\[
       \MI(R;W)\ge
       \bigl(\mu-\sqrt{\delta[\mu^2+\mu(1-g)]}\bigr)\log_2 D-1 .
\]
For \(r=\lceil2/g\rceil\) and success probability at least \(2/3\), the minimum advice cost is \(\Theta(v\log v)\) bits as \(v\) grows through powers of two. The opening tree may interleave its queries across arrays, and the certificate may use the entire tape.
\end{proposition}
\begin{proof}
On NO, one useful array precludes acceptance, and a full opening succeeds on every nonuseful array. Independence gives soundness \((1-g)^r\). On the single-cycle YES graph, a partial proof leaves exactly \(v\) cells unopened. On a useful array these must be the \(v\) cells representing one. A successful tree therefore reads no bit in any of those cells.

We use this last fact to remove the information about the supports from the answers available to the tree. Let \(E\) record which arrays are useful, \(K\) count them and \(S\) be the tuple of their supports. Given \(E\), this tuple is uniform over \(D^K\) possibilities. Make an auxiliary tape \(Z_0\) from \(R\) by replacing every one-cell on each useful array by an independent fresh zero-cell word. Keep every other word. Given \(E,S\), all words on each useful array now have the same independent zero-cell law. The nonuseful arrays are independent of \(S\) given \(E\). Thus \(Z_0\) and \(S\) are conditionally independent given \(E\).

Run the tree specified by the actual \(W\) on \(Z_0\). Whenever the original run succeeded, this tree follows exactly the original path. Indeed, after any common sequence of answers it makes the same next query, and that query misses every replaced bit. This argument allows the tree to switch arrays at any step. On each useful array the unopened cells at the end of the path recover the support.

We have therefore described a decoder of \(S\) from \(E,W,Z_0\). If the tree yields an invalid candidate, let the decoder return an arbitrary legal one. Its conditional error probability \(e(E)\) satisfies \(\E e(E)\le\delta\). Given \(R\), we can produce \(E,S,Z_0\) with randomness independent of \(W\). Data processing and the chain rule give
\[
 \MI(R;W)\ \ge\ \MI(E,Z_0,S;W)\ \ge\ \MI(S;W\mid E,Z_0).
\]
The right side is the difference between the uncertainty in \(S\) before and after learning \(W\), given \(E,Z_0\). Conditional independence gives
\[
                  H(S\mid E,Z_0)=\E K\log_2 D=\mu\log_2 D .
\]
At perfect completeness the decoder makes no error, so \(H(S\mid E,Z_0,W)=0\). In general one bit suffices to record whether decoding failed. Only on failure must we specify a support tuple among the \(D^K\) possibilities. Thus
\[
                H(S\mid E,Z_0,W)\le1+\E[K e(E)]\log_2D .
\]
Since \(K\) is binomial with parameters \(r,g\), its mean is \(\mu\) and its variance is \(\mu(1-g)\). Cauchy--Schwarz and \(e(E)^2\le e(E)\) give
\[
 \E[K e(E)]\le\sqrt{\E K^2\,\E[e(E)^2]}
             \le\sqrt{(\mu^2+\mu(1-g))\delta}.
\]
This proves the two lower bounds.

For the upper bound take the opening set itself as advice. The tree simply opens that set. On the single-cycle graph the usefulness flag and, on a useful array, the support determine the set. Their joint entropy is \(h_2(g)+g\log_2D\) per copy. Summing over the \(r\) independent copies gives the stated upper bound.

To estimate \(g\), first count the ones. Their number is binomial with mean \(v=N^2p\), so Stirling's formula gives probability \(\Theta(v^{-1/2})\) of exactly \(v\) ones. Given this count, the occupied cells form a uniform \(v\)-element set. Each pair shares a row or column with probability \(O(1/N)\). A union bound gives collision probability \(O(v^2/N)=O(1/v)\). With distinct rows and columns, the induced permutation is uniform. Of its \(v!\) possible values, \((v-1)!\) form a single cycle. Multiplying these probabilities gives \(g=\Theta(v^{-3/2})\). The formula for \(D\) gives \(\log_2 D=\Theta(v\log v)\).

Finally take \(r=\lceil2/g\rceil\). Then \(2\le\mu<2+g\) and \((1-g)^r\le e^{-2}\). At \(\delta=1/3\) the square root in the lower bound is at most \(\mu\sqrt{(1+1/\mu)/3}\le\mu/\sqrt2\). Hence a positive constant times \(\log_2 D\) remains. The flag cost \(r h_2(g)\) in the upper bound is \(O(\log v)\), giving the asserted order. For \(v=8\) we obtain \(r=128\), and the perfect-completeness bounds are about 251 and 266 bits.
\end{proof}

\section{Related models and open questions}\label{sec:discussion}

\paragraph{Two characterizations of \(\NI\).}
Our reduction uses the entropy characterization of public-string \(\NI\) due to Goldreich, Sahai and Vadhan \cite[full version, Theorem~1.3]{gsv}. The circuit is built from the transcript simulator and the verifier. The restrictions on the trees enter when we estimate the entropy of its output. A different characterization concerns the length of the shortest description of an individual string on a fixed universal machine, its \emph{Kolmogorov complexity}. For promise problems whose YES and NO sets are both decidable, Allender, Hirahara and Tirumala characterize \(\NI\) by randomized polynomial-time reductions to distinguishing high from low Kolmogorov complexity \cite[Theorem~14, author version]{aht}. Their reductions have negligible error and require the output length to be at least a fixed positive power of the input length.

\paragraph{What does the simulator have to reproduce?}
In the \emph{help model}, a dealer supplies information for the proof. In the construction of Chailloux, Ciocan, Kerenidis and Vadhan, the dealer supplies commitments, which encode hidden values so that they can later be revealed and checked. Their simulator randomly completes the hidden string before generating commitments and openings \cite[proof of Theorem~7.11, full version]{cckv}. Here we need to control the distribution of the completed string itself.

Quach, Rothblum and Wichs impose a simulation condition they call \emph{special zero knowledge} \cite[Definition~4.3, full version]{qrw}. A transformation of the tape must preserve the values at all positions the honest prover opens. The real and simulated proofs are compared jointly with the transformed tape, even when the statement and witness are chosen after that tape is seen. The public selector of Section~\ref{sec:public} has a different task. On each original tape it must reproduce the distribution of the opening set, with no obligation to simulate the certificate.

\paragraph{What do the leaves tell us?}
The leaf averages in Section~\ref{sec:four} are conditional probabilities. Arieli, Babichenko, Sandomirskiy and Tamuz ask which joint laws can arise when several agents start with a common distribution on a binary state and each updates its probability after receiving a signal \cite{posteriors}. In their setting all agents estimate the probability of the same event. Here each \(b_i\) estimates a different event, acceptance with tree \(i\), given the leaf of that tree. These events are mutually exclusive, which is why the proof can use \(\sum_i a_i\le1\).

\paragraph{Who chooses the positions?}
In a \emph{probabilistically checkable proof}, the verifier reads selected positions of a proof string. For each prescribed polynomial query bound, Gur, O'Connor and Spooner give polynomial-size proofs for \(\mathsf{NP}\) with perfect zero knowledge against verifiers that may choose their queries adaptively within that bound \cite[Theorem~2 and Definition~2.10, preprint]{pcp}. The honest verifier chooses a constant number of queries before seeing any answers. In our setting the prover sees the random tape before choosing a tree, and one tree can read every bit. If a verifier choosing proof positions received a hint from the witness, that hint would need its own privacy condition. Even a single bit can distinguish two witnesses.

\paragraph{What does an opening cost?}
Several results concern the length of a proof or of the public randomness. Mu, Nassar, Rothblum and Vasudevan give a single proof for a batch of \(k\) instances of the same public-string \(\NI\) problem, each of length \(n\). For \(k\le2^{n^{0.01}}\), both communication and public randomness have length polynomial in \(n\) and \(\log k\) \cite[Theorem~1.1]{batch}. A \emph{hidden-bits generator} implements hidden bits with public parameters and proofs authenticating the opened values. Assuming that the RSA function is hard to invert, Branco and coauthors give a construction in which both the public string and the proof for opening any subset have size polynomial in the security parameter and the logarithm of the number of bits \cite[full version, informal Theorem~4]{hbg}. Proposition~\ref{prop:cycles} measures the information a tree needs to \emph{choose} the positions for one prescribed verifier. Its lower bound applies even when authenticating the choice is inexpensive.

\paragraph{Two questions at constant soundness.}
At completeness \(2/3\) and soundness \(1/3\), do five arbitrary opening trees always give fair completion a uniform positive entropy margin? The three-point law in Section~\ref{sec:reversal} shows that a proof must use some property of the trees beyond the two moment estimates of Lemma~\ref{lem:two-estimates}.

At the same parameters, does a logarithmic information bound suffice for membership in \(\NI\)? Theorem~\ref{th:advice} gives this conclusion when soundness is negligible. At constant soundness, six bits of advice suffice for the reversal in Proposition~\ref{prop:reverse}. A reduction that uses the simulator differently could still give a public-string proof.

\appendix
\section{The scalar inequality for four trees}\label{app:scalar}

For \(x>0\), the difference between the right and left sides of \eqref{eq:majorant}, divided by \(x\), is
\[
 F_w(x)=-\frac{15}{32}+\frac{x}{4}-\ln(x/3)
                 -\frac{51w}{64x}+\frac{9w}{128x^2}.
\]
For each \(x\) this is affine in \(w\), so its minimum on \(0\le w\le1\) occurs at an endpoint. We check the two endpoints separately.

For \(w=0\), the derivative \(1/4-1/x\) changes sign from negative to positive at \(4\). The minimum is \(17/32-\ln(4/3)>0\), since \(\ln(1+t)\le t\) for \(t\ge0\).

For \(w=1\), differentiation gives
\[
 F'_1(x)=\frac{(x-1/4)(x-3/4)(x-3)}{4x^3}.
\]
The two local minima occur at \(1/4\) and \(3\), with values \(\ln12-79/32\) and \(3/128\), respectively. The derivative is negative before \(1/4\) and positive after \(3\), so these values suffice. To check the first without rounding, use
\[
 \ln\frac{1+t}{1-t}=2\sum_{j=0}^{\infty}\frac{t^{2j+1}}{2j+1},\qquad 0<t<1 .
\]
All terms are positive. The first two at \(t=1/3\) give \(\ln2>56/81\), and the first three at \(t=1/2\) give \(\ln3>263/240\). Hence \(\ln12=2\ln2+\ln3>79/32\). Both endpoint functions are positive for \(x>0\), which proves \eqref{eq:majorant}.

\end{document}